\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdftitle={The sharp prefactor below the transition for finite-time Laplace Gram matrices},pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\theoremstyle{remark}\newtheorem{remark}{Remark}\theoremstyle{plain}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathsf L}
\newcommand{\BB}{\mathsf B}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cR}{\mathcal R}
\newcommand{\cW}{\mathcal W}
\newcommand{\cK}{\mathcal K}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\allowdisplaybreaks
\title{The sharp prefactor below the transition for\\finite-time Laplace Gram matrices}
\author{Sultan Zhanakhmetov\\[-1pt]\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the relative asymptotics of individual eigenvalues of a Laplace Gram matrix observed up to time $\tau n$, strictly below the critical time at a fixed spectral fraction. For analytic midpoint grids with quadrature weights and one regular band, the prefactor is $2\pi$ when the rate is evaluated at $(k-1/2)/n$. We verify the interval condition for the uniform grid on $[1,2]$. The proof compares the cost of adjoining one exponential with a Cauchy determinant and transfers this comparison to consecutive sums of principal minors.
\end{abstract}

\section{The finite-time problem}
A finite observation time can change an exponentially small eigenvalue by an exponential factor. The variational limit in \cite[Theorem 1]{L} determines the resulting rate. We ask what remains after the exponential is removed. For the half-line problem the midpoint convention gives a factor $2\pi$ under a regularity assumption \cite[Theorem 1.1]{C}. Below the transition even the equilibrium measure changes.

Let $\varphi$ be real analytic near $[0,1]$, with $\varphi(0)=a>0$, $\varphi(1)=b$ and $\varphi'>0$ throughout. For $0\le i<n$ set
\[
 t_i=(i+1/2)/n,\quad x_i=\varphi(t_i),\quad w_i=\varphi'(t_i)/n,\quad T=n\tau,
 \qquad \LL_{ij}=\sqrt{w_iw_j}\int_0^T e^{-(x_i+x_j)t}\dd t .
\]
We compare $\LL$ with the infinite-time matrix $C_{ij}=\sqrt{w_iw_j}/(x_i+x_j)$. Write $\lambda_1\ge\cdots\ge\lambda_n>0$. Put $\gamma_0=\varphi_\#dt$ and use the kernel and energy
\[
 G(x,y)=\log\frac{x+y}{|x-y|},\qquad E(\sigma)=\int G\sigma\dd\sigma,\qquad
 M_\sigma(s)=\int\frac{d\sigma(x)}{\sqrt{x^2+s^2}}.
\]
For $0<v<1$ minimize over $0\le\sigma\le\gamma_0$ of mass $v$ and put
\[
 R_\tau(\sigma)=\int_0^\infty s(M_\sigma(s)-\tau/2)_+^2\dd s,\quad
 F_\tau(v)=\min_\sigma(E(\sigma)+R_\tau(\sigma)),\quad S_\tau=F_\tau'.
\]
Write $\mu_{\tau,v}$ for the minimizer and $\mu_v$ for the minimizer of $E$ alone. Here $v_+=\max(v,0)$ for a real scalar $v$. We use existence, uniqueness and differentiability from \cite[Sections 2--4]{L}. Fix $q\in(0,1)$ and
\[
 0<\tau<\tau_c(q)=2M_{\mu_q}(0).
\]
For $\mu=\mu_{\tau,q}$ there is a unique $A>0$ with $M_\mu(A)=\tau/2$. Otherwise the first variation of the penalty would vanish, forcing $\mu=\mu_q$ by convexity. Define
\[
 \mathfrak r_s(x)=\sqrt{x^2+s^2},\quad z_s(x)=x+\mathfrak r_s(x),\quad
 u_s(x)=\mathfrak r_s(x)-x=s^2/z_s(x),\quad \psi=z_A\circ\varphi .
\]

In the transformed variable let
\[
 \gamma=\psi_\#dt,\quad \nu=(z_A)_\#\mu,\quad \eta=\gamma-\nu,\qquad
 p(z)=\tau A^2/z,\quad V=2G\gamma-p.
\]

\paragraph{Bands and constraints.}
Following \cite[Definitions 1--3]{BKMM}, we describe maximal open intervals by the particle density relative to the grid, $d\nu/d\gamma$. A \emph{band} has analytic density strictly between zero and one. A \emph{void} has density zero and a \emph{saturated region} has density one. Passing to holes replaces the relative density by its complement, exchanging voids and saturated regions and preserving bands.

\paragraph{Regular interval condition (RI).}
The support of $\eta$ is one interval $I=[l,r]\Subset\psi((0,1))$. Its density in $z$ is $\sqrt{(z-l)(r-z)}$ times a strictly positive real analytic function on a neighborhood of $I$. The density of $(\psi^{-1})_\#\eta$ is strictly below one throughout. The function $V-2G\eta$ is constant on $I$ and strictly smaller elsewhere on $\psi([0,1])$. Thus $(l,r)$ is the only band and $I$ is its closure. Both exterior intervals are saturated for particles and voids for holes.

\begin{theorem}\label{main}
For the grid and weights above, fix $q\in(0,1)$ and $0<\tau<\tau_c(q)$. Assume (RI) at this pair. For every fixed $K<\infty$, uniformly over $|k-nq|\le K$,
\begin{equation}\label{result}
 \lambda_k(\LL)=2\pi\exp\{-nS_\tau((k-1/2)/n)\}(1+o(1)).
\end{equation}
If $e_I=\min_{\omega\in\mathcal P(I)}E(\omega)$, where $\mathcal P(I)$ denotes probabilities on $I$, then $\lambda_{k+j}/\lambda_k\to\exp(-2e_Ij)$ for every fixed integer $j$. For $\varphi(t)=1+t$, condition (RI) holds for all such pairs.
\end{theorem}

Both parameters are fixed before $n$ tends to infinity. The constants may deteriorate as $\tau$ approaches $\tau_c(q)$. Multiplying all weights by a constant multiplies the prefactor by the same constant.

\paragraph{Observation time and exponential fitting.}
Bertero, Boccacci and Pike studied resolution in the presence of noise \cite{BBP1} and the placement of sampling times \cite{BBP2}. For fixed rates, letting the sampling step tend to zero at fixed total time in \cite[(3.1)]{BBP2} gives our kernel before quadrature weighting. Bertero and Gr\"unbaum \cite[Section 2]{BG85} formulate the continuous problem on two intervals. For continuous rates in $[1,\gamma]$ and observations at $0,d,\ldots,(N-1)d$ with $0<d\le1$, Bertero, Brianzi and Pike \cite[(3.11)]{BBP3} bound the absolute change in squared singular values from truncating the infinite sampling sequence by $e^{-2Nd}/(Nd)$. The following comparison concerns our discrete rates and continuous observation.

\begin{remark}[What an absolute error bound can detect]\label{norm}
Allow any fixed $\tau>0$ in this remark. Write $F_C(q)=E(\mu_q)$ and $S_C=F_C'$ as in \cite[Theorem 1]{L}. Put $\tau_{\rm norm}(q)=S_C(q)/(2a)$. For $k/n\to q\in(0,1)$,
\[
 \lim_{n\to\infty}\frac1n\log\frac{\|C-\LL\|}{\lambda_k(C)}
 =S_C(q)-2a\tau,\qquad
 \tau_{\rm norm}(q)>\tau_c(q)+\frac{2a^2}{3}\int x^{-3}\dd\mu_q(x).
\]
Indeed, the first diagonal entry and the trace of the positive tail both have exponential rate $-2a\tau$. Apply \cite[Theorem 1]{L} to $\lambda_k(C)$. By the variational inequalities in \cite[Section 4]{L}, $U=G\mu_q$ is at most $S_C(q)/2$ on the particle support and at least this level on the support of $\gamma_0-\mu_q$. The particle support contains $a$, since otherwise $U$ would increase strictly from $a$ to its first point, contradicting these inequalities. Now integrate $\log((1+z)/(1-z))>2z+2z^3/3$ at $z=a/x$ against $\mu_q$ and divide by $a$.

Thus for $\tau_c(q)<\tau<\tau_{\rm norm}(q)$ the relative Weyl bound grows exponentially while the relative eigenvalue error decays exponentially by \cite[Theorem 1]{L}. For uniform midpoints on $[1,2]$ at $q=1/2$ the two times are approximately $0.719$ and $1.256$. At $\tau=1$, $n=35$ and $k=(n+1)/2=18$, the bound is about $5.7\times10^{4}$ while $1-\lambda_k(\LL)/\lambda_k(C)$ is about $3.8\times10^{-7}$. In this grid $\|C-\LL\|\sim e^{-2n\tau}/(4n\sinh\tau)$, since the entries after scaling by $ne^{2n\tau}$ and extending by zero converge in square sum by geometric domination to $e^{-\tau(i+j+1)}/2$ for $i,j\ge0$.
\end{remark}

\paragraph{Strategy of the proof.}
We freeze the active radius $A$ and transform the quadratic part of the energy into a Cauchy energy. Complementary minors then give an ensemble of missing nodes whose continuous normalization determines the prefactor. To return to finite time we compute the cost of adding one exponential by constructing an entire function with prescribed zeros. This calculation uses the radius of the chosen subset. Concentration allows us to replace it by the same $A$ for two consecutive subset sizes. A local coefficient argument then identifies the individual eigenvalue.

\section{Freezing the radius}
The frozen energy has the correct curvature at $q$. Keeping its radius fixed also ensures that a large constant in the determinant comparison cancels exactly.

Put $\cR^s(\sigma)=\int_0^s t(M_\sigma(t)-\tau/2)^2\dd t$ and let $F^A$ be the minimum of $E+\cR^A$ at each mass. Direct integration gives
\[
 \int_0^s\frac{t\dd t}{\mathfrak r_t(x)\mathfrak r_t(y)}
 =\log\frac{\mathfrak r_s(x)+\mathfrak r_s(y)}{x+y},\qquad
 \frac{\mathfrak r_s(x)+\mathfrak r_s(y)}{|x-y|}=\frac{z_s(x)+z_s(y)}{|z_s(x)-z_s(y)|}.
\]
Thus
\begin{equation}\label{frozen}
 E(\sigma)+\cR^A(\sigma)=E((z_A)_\#\sigma)-\tau\sigma(u_A)+\tau^2 A^2/8 .
\end{equation}
We use $\sigma(f)=\int f\dd\sigma$. At $\mu$ the two penalties agree to first order. Convexity gives the same minimizer, and the common level of $2G\nu-p$ on $I$ is $S=S_\tau(q)$ by two-sided variations there.

\begin{lemma}\label{curvature}
Under (RI), $F_\tau(q+t)=F^A(q+t)+O(|t|^3)$ and $S_\tau(q+t)=S+2e_I t+o(|t|)$.
\end{lemma}
\begin{proof}
For either problem compare its optimizer at $q+t$ to $\mu+t\sigma_0$ with a bounded probability density supported on a compact subinterval of the band in the original variable. Both signs are admissible for small $|t|$. The first variation of any admissible change is at least $tS$, and the penalty is convex with quadratic Taylor bound on this trial path. Thus the difference $\zeta$ of optimizers satisfies $E(\zeta)=O(t^2)$.
In log coordinates $G$ is the sum of the positive definite kernels $2e^{-(2j+1)|u-v|}/(2j+1)$ for $j\ge0$. The first term controls the squared $H^{-1}$ norm by Fourier transformation. Testing against smooth extensions of $1/\mathfrak r_s$ gives $M_{\mu+\zeta}(s)-M_\mu(s)=O(|t|)$ near $A$. Since $M'_\mu(A)<0$, the cutoff moves by $O(|t|)$. Integrating the squared discrepancy on this strip costs $O(|t|^3)$ for either optimizer, which proves the first assertion.

In the transformed coordinate the frozen minimizers increase with mass. Here are details of the comparison. For two masses take the smaller optimizer minus the larger, calling the difference $\xi$. Let $c$ be half the corresponding difference of levels. The levels are subgradients of the convex minimum, so $c\le0$. By the occupied and available support inequalities, $G\xi\ge c$ on $\supp\xi^-$ and $G\xi\le c$ on $\supp\xi^+$. The external field cancels. Extend the potential to the right half-plane with kernel $\log|(z+y)/(z-y)|$. It is continuous, superharmonic off $\supp\xi^-$, zero on the boundary and tends to zero at infinity. The minimum principle gives $G\xi\ge c$ everywhere. At a positive Lebesgue point of the density of $\xi$ this would give a minimum with transverse derivative $-\pi\xi'(x)<0$ from above, by the Poisson kernel. Hence $\xi^+=0$. The support inequalities used here follow by moving mass between occupied and available neighborhoods, as in \cite[Section 4]{L}.

The transformed difference quotient of frozen optimizers is therefore a probability $\omega_t$. The excess over the tangent is $t^2 E(\omega_t)$ plus the nonnegative work against the obstacles. The trial density bounds the excess by $t^2E((z_A)_\#\sigma_0)$. On compact sets disjoint from $I$ the strict level gap bounds the work below by a positive constant times $|t|$ times the mass there of $\omega_t$. Every weak limit is supported on $I$. Lower semicontinuity gives the lower coefficient $e_I$. For the upper bound truncate the equilibrium density
\[
 d\omega(z)=\frac{c_I\dd z}{\sqrt{(z^2-l^2)(r^2-z^2)}}
\]
to compact interior intervals and renormalize. Here $c_I$ gives mass one. The potential is constant on $I$ since its derivative reduces under $y\mapsto y^2$ to the vanishing Hilbert transform of the arcsine density. Positivity of the energy proves minimality. This gives the quadratic expansion with coefficient $e_I$ for both minima. Bound the derivative of $F_\tau$ by secants at $q+t$ with steps $\pm\eps |t|$, then let $t\to0$ and $\eps\downarrow0$.
\end{proof}

\section{Two consecutive minor sums}
We now isolate the comparison needed at finite time. For a positive definite matrix $K$ write $Z_j(K)=\sum_{|P|=j}\det K_P$ and $a_j(K)=Z_j(K)/Z_{j-1}(K)$, with $Z_0=1$. Define
\[
 C_{ij}=\frac{\sqrt{w_iw_j}}{x_i+x_j},\qquad
 \BB(s)_{ij}=\frac{\sqrt{w_i z_s'(x_i)w_j z_s'(x_j)}}{z_s(x_i)+z_s(x_j)}
 e^{T(u_s(x_i)+u_s(x_j))/2},\qquad \BB=\BB(A).
\]
For $\sigma_P=n^{-1}\sum_{i\in P}\delta_{x_i}$ the Cauchy determinant gives
\begin{equation}\label{exact}
 \log\frac{\det\BB(s)_P}{\det C_P}=T^2s^2/8-n^2\cR^s(\sigma_P).
\end{equation}
Indeed, the diagonal ratio $xz'_s(x)/z_s(x)=x/\mathfrak r_s(x)$ supplies the diagonal of the smooth double integral. Each pair supplies $((x+y)/(\mathfrak r_s(x)+\mathfrak r_s(y)))^2$. No singular atomic energy is needed.

Use $\PP_{K,j}$ for the law proportional to $\det K_P$ at size $j$, and set
\[
 d_A(P)=e^{T^2A^2/8}\frac{\det\LL_P}{\det\BB_P},\qquad
 D_j=\E_{\BB,j}d_A=e^{T^2A^2/8}\frac{Z_j(\LL)}{Z_j(\BB)}.
\]
The next two propositions use the same fixed matrix $\BB$ for every shift.
\begin{proposition}\label{propA}
Under the assumptions of Theorem~\ref{main}, uniformly for $j=nq+O(1)$,
\[
 \log a_j(\BB)=\log(2\pi)-nS-2e_I(j-nq-1/2)+O(n^{-1}).
\]
\end{proposition}
\begin{proposition}\label{propB}
Under the same assumptions $\log D_j-\log D_{j-1}=o(1)$ uniformly for $j=nq+O(1)$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{main} given the propositions]
The exact identity $a_j(\LL)=a_j(\BB)D_j/D_{j-1}$ cancels the full exponential constant. Lemma~\ref{curvature} gives
$\log a_j(\LL)=\log(2\pi)-n S_\tau((j-1/2)/n)+o(1)$.
For each fixed integer $s$ the two estimates on an enlarged fixed window give $a_{k+s}(\LL)/a_k(\LL)\to\rho^s$, $\rho=e^{-2e_I}\in(0,1)$. By \cite[Proposition 9.1(ii)]{C}, positive eigenvalues with these coefficient ratios and $k,n-k\to\infty$ satisfy $\lambda_k/a_k\to1$.

To see the index explicitly, divide $\det(1+w\LL/a_k(\LL))$ by its degree-$k$ term. Its Laurent coefficients converge to $\rho^{s(s+1)/2}$ at each integer $s$. Newton's inequalities make the consecutive coefficient ratios nonincreasing, bounding both tails geometrically on any fixed compact annulus after a sufficiently large fixed index. The limiting Laurent series has Jacobi product
$\prod_{j\ge1}(1-\rho^j)(1+\rho^jw)(1+\rho^{j-1}/w)$.
Its winding numbers just inside and just outside the unit circle are $-1$ and zero. Uniform convergence and the pole of order $k$ give $k-1$ and $k$ zeros there. The $k$th zero in modulus is $a_k(\LL)/\lambda_k$, proving the assertion and its shifted versions. The uniform-grid claim is proved in the appendix.
\end{proof}

\section{Missing nodes and absolute normalization}
We prove Proposition~\ref{propA} and the mean estimate needed later. The exponential factor in $\BB$ violates the polynomial weight bounds of \cite[Theorem 1.1]{C}. Passing to the missing nodes places this factor in the leading field.

Write $z_i=\psi(t_i)$, $\widetilde w_i=\psi'(t_i)/n$, $d=1-q$, $\ell=n-j$, $b_\ell=\ell-nd$, $\theta=\eta/d$, and $W=V/d$. For the complement $J$ of $P$, let $\mathcal D(g)$ denote the sum below with an additional source $g$. Direct division by the full determinant gives
\begin{align*}
 Z_j(\BB)&=\det\BB\,(4\pi^2)^{-\ell}\mathcal D(0),\\
 \mathcal D(g)&=\sum_{|J|=\ell}\prod_{i\in J}\frac{v_i}{2z_i}e^{-np(z_i)+g(z_i)}
 \prod_{\substack{i<m\\i,m\in J}}\left(\frac{z_i-z_m}{z_i+z_m}\right)^2,\\
 v_i&=\frac{4\pi^2}{\widetilde w_i}\left(2z_i\prod_{m\ne i}\frac{z_i+z_m}{|z_i-z_m|}\right)^2.
\end{align*}
Here and below the products in a subset use the original node ordering. The last pair product corrects double counting when both nodes are missing. By \cite[Lemma 3.1, (3.1)]{C}, on interior compact sets
\[
 v_i e^{-np(z_i)}=\widetilde w_i\exp\{nV(z_i)+J_1(z_i)/n+O(n^{-3})\}.
\]
Here $\psi$ satisfies the grid bounds there by positivity and two-sided derivative bounds. With $D(t,u)=\log((\psi(t)+\psi(u))(t-u)/(\psi(t)-\psi(u)))$ continued at equality,
\[
 12J_1(\psi(t))=1/t+1/(1-t)-D_u(t,1)+D_u(t,0).
\]
This correction comes from midpoint summation of $D$ and Stirling's formula for the two half-shifted gamma factors. Globally the log weight is $nV(z_i)+O(\log n)$ before adding $g$. Both $J_1$ and $V$ are analytic on interior compact intervals, as follows for $V$ by integrating $D(t,u)-\log|t-u|$ in $u$.

\subsection{A common quadrature estimate}
Choose a closed interval $X$ slightly larger than $I$ and interior to the grid range, so the analytic density factor stays positive on $X$. Define
\[
 I_\ell[W;H]=\frac1{\ell!}\int_{X^\ell}
 \prod_i e^{\ell W(y_i)+H(y_i)}\frac{dy_i}{2y_i}
 \prod_{i<m}\left(\frac{y_i-y_m}{y_i+y_m}\right)^2 .
\]
\begin{lemma}\label{quad}
For bounded real sources $g$ on the grid range, holomorphic and uniformly bounded on a common neighborhood of $X$, and bounded $b_\ell$,
\[
 \log\mathcal D(g)=\log I_\ell[W;-b_\ell W+J_1/n+g]+O(n^{-2}).
\]
\end{lemma}
\begin{proof}
The argument adapts \cite[Section 4]{C}. We give the details that allow the field to change. Among all positive measures of mass $d$ on the grid range, $\eta$ uniquely maximizes $\xi(V)-E(\xi)$. Indeed the difference from its value at $\eta$ is
\[
 (\xi-\eta)(V-2G\eta-S)-E(\xi-\eta)\le0
\]
by (RI) and positivity of $G$. No upper density constraint is needed for this inequality.

Align the ends of $\psi^{-1}(X)$ with multiples of $1/n$ by moving them $O(1/n)$, giving an interval $X_n$ in physical coordinates. Consider the full discrete sum and also labeled integrals on $X_n$ with ideal field $nV+J_1/n+g$ and base measure $dy/(2y)$. In the latter, any subset of coordinates may instead use midpoint sums in $t$ with the corresponding Jacobian. The empirical measure normalized by $n$ lies outside any fixed weak neighborhood of $\eta$ with probability $O(e^{-cn^2})$, uniformly in the assignment of coordinates. For the upper bound truncate $G$ at a fixed height, restore the diagonal at cost $O(n)$ for this truncation, use compactness, then increase the height. Volume, factorial and global weight errors cost $O(n\log n)$ in the logarithm. For the lower bound use midpoint quantiles of $\theta$ in $t$. If $m$ is the maximum density of the holes in $t$, their gaps are at least $d/(\ell m)>(1+c_0)/n$ since $m<1$. Round the discrete coordinates and integrate the others within $c_1/n$ of their quantiles for sufficiently small $c_1$. Gaps remain at least $c_2/n$. The normalized contribution of the nearest $\epsilon n$ neighbors is bounded by $C n^{-1}\sum_{i\le\epsilon n}\log(Cn/i)$, which vanishes in successive limits. The rest follows by weak convergence. The same proof works on $X\cup X_n$.

For the full discrete law, condition on all but one coordinate. When their measure is sufficiently close to $\eta$, the log weight divided by $n$ outside $X_n$ is below $S-c$ by truncation and the strict gap. On a fixed subinterval inside $I$ a positive fraction of the nodes are available by $m<1$. At every available node there the exponent is at least $S-\epsilon$ for large $n$ by the same nearest-neighbor bound, since the other nodes are discrete. The exceptional remaining configurations are exponentially rare by the preceding concentration and removal of one atom. A union bound localizes all coordinates with relative loss $O(e^{-c'n})$. Replacing the weights on $X_n$ now costs $O(n^{-2})$ in the logarithm.

Symmetrize with $1/\ell!$, since collisions have zero weight. Holding the other coordinates $y_i$ fixed, the one-variable integrand in $t$ is
\[
 f(t)=\frac{\psi'(t)}{2\psi(t)}e^{(nV+J_1/n+g)(\psi(t))}
 \prod_i\left(\frac{\psi(t)-y_i}{\psi(t)+y_i}\right)^2 .
\]
For good remaining measures the integral is at least $m_f=e^{n(S-\epsilon)}$ by Jensen on an interior subinterval. Averaging the logarithm of each pair over this interval gives a continuous function of the other point, even at collisions. This also supplies the continuous localization bound for replacing $X_n$ by $X$ using their union.

On a thin rectangle about the aligned interval $f$ is holomorphic. On the vertical ends $n^{-1}\log|f|\le S-c$ by the strict gap and truncation from below of the log pair factor. On the horizontal sides at height $y$ the limiting upper bound is $S+2\pi m y+O(y^2)$. The real part of the analytic terms changes by $O(y^2)$ and the singular increment is bounded by
$m\int_{\R}\log(1+y^2/v^2)\dd v=2\pi m y$.
Choose $y$ first, then $\epsilon$ smaller than the available margin to $2\pi y$, then the weak neighborhood. At fixed height the kernels are continuous since $\psi$ is univalent in a thin neighborhood by compactness and local invertibility. Thus for some $c'>0$ the bounds are $m_f e^{(2\pi y-c')n}$ on the horizontal sides and $m_f e^{-c'n}$ on the ends. The midpoint estimate \cite[Lemma 4.2]{C} gives relative error $O(e^{-c'n})$ for one replacement. Bad remaining configurations have relative mass $O(e^{-c''n^2})$ under each of the two adjacent mixed laws separately. Multiplying the $\ell$ ratios proves the claim, since $\ell W-b_\ell W=nV$.
\end{proof}

\subsection{The linear and quadratic terms}
The continuous inputs are \cite[Lemmas 8.1, 10.2 and Theorem 10.1]{C}. In that paper the interaction is $2G$ and the reference measure is exactly $dy/(2y)$. Its condition (P) holds with both fields equal to $W$ and both probabilities equal to $\theta$. Indeed $W-2G\theta=S/d$ on $I$ and is strictly smaller everywhere else in $X$. The two edges are interior and the positive analytic factor extends across $X$. This also checks the extra strictness in the absolute normalization theorem. With $f_W=\theta(W)-E(\theta)$ those results give, for uniformly bounded analytic sources on a fixed neighborhood,
\begin{align*}
 \log I_\ell[W;0]&=\ell^2 f_W+\ell\log(2\pi)-\tfrac1{12}\log\ell+C_W+O(\ell^{-1}),\\
 \log\frac{I_\ell[W;H]}{I_\ell[W;0]}&=\ell\theta(H)+\tfrac12\cC(H,H)+O(\ell^{-1}),\\
 \cC(g,W)&=\theta(g)-\omega(g)
\end{align*}
with a symmetric bilinear form $\cC$ and the probability $\omega$ of Lemma~\ref{curvature}. The first expansion uses the matrix integral expansions of \cite[Theorem 1.4]{BG} and \cite[Corollary 7.2]{BGK} through \cite[Section 10]{C}. The diagonal from $dy/(2y)$ cancels the diagonal term in the loop equation, so there is no further linear term in the source.

\begin{proof}[Proof of Proposition~\ref{propA}]
Integrating the level equality against $\theta$ and $\omega$ gives $\theta(W)=S/d+2E(\theta)$ and $\omega(W)=S/d+2e_I$. Thus
\[
 \ell^2 f_W-b_\ell\ell\theta(W)+\tfrac12 b_\ell^2\cC(W,W)
 =n^2d^2 f_W+nb_\ell S-b_\ell^2e_I .
\]
In Lemma~\ref{quad} the source correction $J_1/n$ contributes $d\theta(J_1)+O(n^{-1})$. Combining the two normalizations yields
\[
 \log Z_j(\BB)=C_n+nb_\ell S-b_\ell^2e_I-\ell\log(2\pi)+O(n^{-1})
\]
with $C_n$ independent of the shift, since $\log\ell=\log(nd)+O(n^{-1})$. The complementary weights contribute $-\log(4\pi^2)$ per missing node and the continuous integral contributes $\log(2\pi)$. This accounting uses the diagonal normalization of the Cauchy determinant. In particular the source expansion above has no order-one term linear in the source. Replacing $j$ by $j-1$ increases $b_\ell$ and $\ell$ by one. Subtraction gives the stated midpoint and prefactor. The error is bounded by twice the uniform remainder.
\end{proof}

\begin{lemma}\label{center}
Let $X_P=\sum_{i\in P}1/\mathfrak r_A(x_i)-n\tau/2$. Then $\E_{\BB,j}X_P=O(1)$ for $j=nq+O(1)$.
\end{lemma}
\begin{proof}
Take $g=\pm f$ with $f(z)=2z/(z^2+A^2)$, analytic near the positive interval. Lemma~\ref{quad} and the source expansion alone yield $\log(\mathcal D(g)/\mathcal D(0))=n\eta(g)+O(1)$. The full midpoint sum of $f$ is $n\gamma(f)+O(1/n)$. Since $f(z_A(x))=1/\mathfrak r_A(x)$ and $\nu(f)=\tau/2$, subtraction gives $\log\E_{\BB,j}e^{\pm X_P}=O(1)$. Apply Jensen.
\end{proof}

\section{The cost of adjoining one exponential}
The local calculation allows arbitrarily close distinct nodes. It uses the radius of the current subset, which will be replaced by $A$ in the next section.

\begin{lemma}\label{insert}
For distinct nodes in $[a,b]$ with positive weights, suppose $M_{\sigma_P}(0)\ge\tau/2+c$ for fixed $c>0$. Let $M_{\sigma_P}(r_P)=\tau/2$. Uniformly for these sets and $i\notin P$, with $P+i=P\cup\{i\}$,
\[
 \frac{\det\LL_{P+i}}{\det\LL_P}
 =(1+o(1))\frac{\det\BB(r_P)_{P+i}}{\det\BB(r_P)_P}.
\]
\end{lemma}
\begin{proof}
Write $x=x_i$. We have $|P|\asymp n$ and $r_P$ in a compact subset of $(0,\infty)$ since $M_{\sigma_P}(r_P)\le1/r_P$ and $c\le r_P^2/(2a^3)$. The Schur complement divided by $w_i$ is the squared distance of $e^{-xt}$ from the span of the other exponentials on $[0,T]$. Shifting time by $T/2$ and applying the $L^2$ Paley--Wiener theorem gives
\begin{equation}\label{PW}
 e^{-Tx}\sup_H |H(x)|^2/\|H\|^2,\qquad
 \|H\|^2=\int_{\R}|H(iy)|^2\frac{dy}{2\pi}.
\end{equation}
The functions are entire of exponential type at most $T/2$, have finite norm and vanish at $x_p$ for $p\in P$. Indeed $H(w)=\int_0^T f(t)e^{-w(t-T/2)}\dd t$. For the upper bound the maximizing $f$ is a finite combination of exponentials by orthogonal projection.

\subsection*{Two banks of a slit}
For $s$ near $r_P$ use the right half-plane $\re z>0$ and put
\[
 w=(z-s^2/z)/2,\quad R=(z+s^2/z)/2,\quad
 z=w+R,\quad z^*=w-R=-s^2/z .
\]
Here $R^2=w^2+s^2$ with $\re R>0$. The $w$-plane has slits $\pm i[s,\infty)$. Locally write $c_p=z_s(x_p)$, $\beta_p=\mathfrak r_s(x_p)$ and
\[
 \cW(z)=e^{TR/2}\prod_{p\in P}\frac{z-c_p}{z+c_p},\qquad
 U(R)=\frac{\cW(z^*)}{\cW(z)}
 =e^{-TR}\prod_{p\in P}\frac{\beta_p+R}{\beta_p-R}.
\]
The identity follows factor by factor from $2\beta_p=c_p+s^2/c_p$. Both moduli on the boundary are one. On the banks $R=iv$, $w=\pm i\sqrt{s^2+v^2}$, and the other bank corresponds to $-v$.

For the extremizer let $F=H(w)/\cW(z)$ and use the Hardy space defined by $\sqrt{w'}F\in H^2(\re z>0)$ with norm $\|F\|_*^2=\int_{\re z=0}|F|^2|dw|/(2\pi)$. The prescribed zeros remove the poles. Integration by parts gives $|H(w)|\le C_n e^{T|\re w|/2}/(1+|w|)$. Since $\re R\ge|\re w|$, the weighted function is bounded near zero and the slit ends and is $O_n(1/|z|)$ at infinity. This proves membership. At $z_0=z_s(x)$ the squared evaluation norm is
\[
 \cK_s(x)=1/(2z_0w'(z_0))=1/(2\mathfrak r_s(x)).
\]
The boundary involution $\mathcal T F(z)=U(R)F(z^*)$ is unitary in the full boundary space since bank exchange preserves $|dw|$. Our $F$ is invariant. If $K_x$ denotes the evaluation vector, projection in the boundary space gives
\[
 |F(z_0)|^2\le\|F\|_*^2\|(K_x+\mathcal T K_x)/2\|_*^2
 =\|F\|_*^2(\cK_s(x)/2+o(1)).
\]
Indeed the phase derivative of $U(iv)$ is $-T+2\sum_p\beta_p/(\beta_p^2+v^2)$. For $s=r_P+O(n^{-2/3})$ it is at most $-c_{\eps,M}n$ on $\eps\le|v|\le M$ and its derivative is $O(n)$. Integration by parts kills the cross term there. The discarded pieces are uniformly small by Cauchy--Schwarz since $\sqrt{w'}K_x$ is a bounded multiple of $(z+z_0)^{-1}$ and the parameters range over compacts. First let $n$ increase, then remove the cutoffs. Both banks together give $\|F\|_*^2\le2\|H\|^2$. At $s=r_P$ this proves the upper bound since the Cauchy insertion divided by $w_i$ equals $e^{-Tx}|\cW(z_0)|^2\cK_s(x)$.

\subsection*{Solving the matching equations}
For the lower bound we make a small displacement so that the matching equations are contractions. Set $\delta=n^{-1/3}$ and $s=r_P+D_0\delta^2$ with $D_0$ large and fixed. Then $\Delta=T-2\sum_p\beta_p^{-1}\asymp D_0/\delta$ by the uniform lower and upper bounds on $-M'_{\sigma_P}$ near $r_P$. For $m=1,2$ set
\[
 V_m(R)=U(R)((s+R)/(s-R))^m .
\]
On $R=u+iv$, $0\le u\le3\delta/2$, Taylor expansion in $u$ gives
\[
 \log|V_m|\le-u\Delta-2u\sum_p\frac{v^2}{\beta_p(\beta_p^2+v^2)}
 +Cnu^3+Cu .
\]
The logarithms are odd in $u$ and third derivatives of each log factor are uniformly bounded. As $n\delta^3=1$, on $u=\delta$ this gives
$|V_m|\le\tfrac12\exp(-c_1n\delta\min(v^2,1))$.
On $\delta/2\le u\le3\delta/2$ the estimate holds with a fixed larger prefactor and possibly smaller $c_1$. Also $|U|\le C$ for $0\le u\le\delta$.

Take rational $h_m$ with possible poles only at $-s$ and decay $O(1/R)$, from the families specified below. Let $C_u$ denote the Cauchy integral along $\re\zeta=u$ directed downwards, with kernel $d\zeta/(2\pi i(\zeta-R))$. On a parallel line at distance $d_0>0$ its $L^2$ norm as an operator is at most one by the Fourier multiplier on a half-line with modulus $e^{-d_0|\xi|}$. Its pointwise bound is $\|f\|_2/(2\sqrt{\pi d_0})$. Solve on $\re R=\delta$
\[
 \rho_m(R)=V_m(R)\{h_m(-R)+(C_\delta\rho_m)(-R)\}.
\]
Reflection takes the argument to a parallel line. The linear part has norm at most $1/2$. The forcing has norm $O(\sqrt\delta)$ by Gaussian integration for $|v|\le1$ and decay of $h_m$ beyond. Thus $\|\rho_m\|_2=O(\sqrt\delta)$. The decay of $h_m$ matters because $|V_m|\to e^{-T\delta}$ as $|v|\to\infty$.

The right side defines a holomorphic function $p_m$ for $\delta/2<\re R<3\delta/2$. It is bounded there by the pointwise estimate in the reflected argument and has norm $O(\sqrt\delta)$ on each vertical line by the same forcing and operator bounds. Set
\[
 J_{m,+}=h_m+C_{2\delta/3}p_m,\qquad
 J_{m,-}=h_m+C_{4\delta/3}p_m
\]
to the right of the first line and left of the second, respectively, avoiding $-s$. In the overlap the residue theorem gives
\begin{equation}\label{jump}
 J_{m,+}(R)-J_{m,-}(R)=p_m(R)=V_m(R)J_{m,-}(-R).
\end{equation}
The left line runs down and the right line up. The horizontal closing segments vanish by boundedness. The reflected point lies to the left of both original and shifted contours. Hence this identity holds throughout an open strip. The functions $J_{m,+}$ on $\re R\ge\delta$ and $J_{m,-}$ on $|\re R|\le\delta$ are uniformly bounded by the distance $\delta/3$ to their respective contours. On the imaginary axis $\|J_{m,-}-h_m\|_2=O(\sqrt\delta)$.

\subsection*{An entire trial function}
Define $F_\pm(w,R)=J_{1,\pm}(R)/(s+R)+wJ_{2,\pm}(R)/(s+R)^2$ and denote by $F_0$ the expression with $h_m$ in place of $J_{m,\pm}$. Use
\[
 H(w)=
 \begin{cases}
 \cW(z)F_+(w,R),&\re R\ge\delta,\\
 \cW(z)F_-(w,R)+\cW(z^*)F_-(w,-R),&0\le\re R<\delta .
 \end{cases}
\]
The two analytic expressions agree in the overlap by \eqref{jump}. A pole $z=-c_p$ requires $R=-\beta_p$ and the central strip avoids $\pm\beta_p$ and $\pm s$. At $w_0=\pm is$ use $R$ as local coordinate, with $w=w_0(1-R^2/s^2)^{1/2}$. The central expression is the sum of an analytic function of $R$ and its reflection, so its series contains only nonnegative powers of $w^2+s^2$. It descends across both branch points. At $w=x_p$ we have $R=\beta_p>\delta$, giving the required zeros.

On the main sheet $|\cW|\le e^{T\re R/2}$ and in the strip the reflected term is controlled by $|U|\le C$. The denominators and bounds on $J$ give
\[
 |H(w)|\le C\,e^{T\re R/2}/(1+|w|),\qquad
 (\re R)^2=(|w^2+s^2|+\re(w^2)+s^2)/2\le(\re w)^2+s^2.
\]
Thus at fixed $n$ the type is at most $T/2$. For the norm we need uniform control. On the banks $H/\cW=F_0+\mathcal T F_0+O_{L^2_*}(\sqrt\delta)$ since $|dw/dv|\le1$. The cross term vanishes by the phase argument above, with $F_0=O((1+|v|)^{-2})$. Counting both banks gives
\[
 2\int_{|y|>s}|H(iy)|^2\frac{dy}{2\pi}=2\|F_0\|_*^2+o(1).
\]
In the gap $w=iy$, $R=\sqrt{s^2-y^2}$ and $|z|=s$. Consequently
\[
 2\log|\cW|=TR-\sum_p\log\frac{\beta_p+R}{\beta_p-R}
 \le C R/\delta-c_2 nR^3.
\]
For $R\le s/2$ use the Jacobian $R/\sqrt{s^2-R^2}$ and put $R=\delta v$. The resulting bound is
\[
 C\delta^2\int_0^\infty v e^{Cv-c_2v^3}\dd v=O(\delta^2).
\] For larger $R$ use exponential decay and finite length in $y$. Hence $\|H\|^2=\|F_0\|_*^2+o(1)$.

\subsection*{Uniform approximation of the evaluation vector}
Put $\xi=(z-s)/(z+s)$, so $w=2s\xi/(1-\xi^2)$ and $v=(R-s)/(R+s)=\xi^2$. The isometry to the disk Hardy space sends $F$ to $F(z(\xi))\sqrt{dw/d\xi}$ by the usual Cayley change after multiplication by $\sqrt{w'}$. For $Q(\xi)=Q_1(\xi^2)+\xi Q_2(\xi^2)$ take $h_m=\sqrt{2s}(1-v)Q_m(v)$. These are admissible rational functions. The image of $F_0$ is exactly $gQ$ with $g=(1-\xi^2)\sqrt{1+\xi^2}$. This class is dense. Indeed $|g(\xi)/g(t\xi)|\le t^{-3/2}$ on the unit circle for $1/2<t<1$, by
$|1\pm t^2\xi^2|^2=(1-t^2)^2+t^2|1\pm\xi^2|^2$.
The ratio tends to one in $H^2$, and $1/g(t\xi)$ is uniformly approximable by polynomials at fixed $t$. Multiplication by any polynomial proves density.

The disk evaluation points lie in a compact subdisk. For each $\eps>0$ a finite list of polynomials therefore approximates all their normalized kernels to accuracy $\eps$. For the selected polynomial $\|F_0\|_*\le1+\eps$ and $|F_0(z_0)|\ge(1-\eps)\sqrt{\cK_s(x)}$. All preceding bounds are uniform over this finite list. At $x$ the contour is a fixed distance away, so $H(x)/\cW(z_0)=F_0(z_0)+O_\eps(\sqrt\delta)$. No lower bound on the nonzero product is needed. Let $n$ increase and then $\eps$ decrease to zero in \eqref{PW}.

Finally the derivative in $s$ of the logarithmic Cauchy insertion is
\begin{equation}\label{der}
 -s/\mathfrak r_s(x)^2+\frac{s}{\mathfrak r_s(x)}(T-2nM_{\sigma_P}(s)).
\end{equation}
This follows by writing each pair ratio as $(x-x_p)/(\mathfrak r_s(x)+\mathfrak r_s(x_p))$. Moving from $r_P$ to $s$ costs $O(\delta^2+n\delta^4)=o(1)$ in the logarithm, proving the lower bound.
\end{proof}

\section{From insertion to consecutive sizes}
A typical insertion has nearly the desired cost. We must control atypical subsets after reweighting, because $D_j$ itself need not be close to one.

\subsection{Two bounds with different purposes}
Fix a small $\epsilon_0>0$. If $|P|=nq+O(1)$ and $|X_P|\le\epsilon_0 n$, then $M_{\sigma_P}(0)\ge\tau/2+c$ for some fixed $c>0$, by the positive minimum of $1/x-1/\mathfrak r_A(x)$ on $[a,b]$. Also $|r_P-A|\le C|X_P|/n$ by the derivative bound near $A$. Lemma~\ref{insert} and integration of \eqref{der}, whose parenthesis at $A$ is $-2X_P$, give
\begin{equation}\label{edge}
 |\log d_A(P+i)-\log d_A(P)|\le o(1)+C(|X_P|+X_P^2)/n .
\end{equation}

To control tails set $b(P)=\log(\det\LL_P/\det C_P)+n^2R_\tau(\sigma_P)$. For all sets with the same activity margin $c$, allowing arbitrary sizes, $b(P+i)-b(P)=o(1)$ uniformly. Indeed use \eqref{exact} with $s=r_P$ for both minors. The new radius differs by $O(1/n)$, so replacing the new frozen penalty by its actual value costs $O(1/n)$ after multiplication by $n^2$, by integration of a square on the intervening strip. Any two active sets can be joined via their union in at most $2n$ steps retaining the margin. Thus $b$ has oscillation at most $n\epsilon_n$ there, $\epsilon_n\to0$. On the smaller region $|X_P|\le\epsilon_0n$ at the prescribed sizes,
\begin{equation}\label{tilt}
 |\log d_A(P)-b(P)|=n^2|\cR^A(\sigma_P)-R_\tau(\sigma_P)|
 \le C|X_P|^3/n
\end{equation}
by the same strip estimate.

\subsection{A tail bound stable under tilting}
For real $t$ tilt $\PP_{\BB,j}$ by $\exp(t\sum_{i\in P}f(z_i))$, with $f$ from Lemma~\ref{center}. This only changes diagonal factors of a positive Cauchy matrix $K$. With $Z=\operatorname{diag}(z_i)$ we still have $ZK+KZ=vv^\top$. For $c_0=\sqrt{\psi(0)\psi(1)}$, put $J=(Z-c_0)(Z+c_0)^{-1}$. Then
\[
 K-JKJ=2c_0(Z+c_0)^{-1}vv^\top(Z+c_0)^{-1}.
\]
Rank-one interlacing and the singular value bound for $JK^{1/2}$ give $\lambda_{i+1}(K)\le\rho_0\lambda_i(K)$ with a fixed $\rho_0<1$ bounding $\|J\|^2$. In an eigenbasis of $K$ the diagonal displacement identity gives $|v_i|^2=2\lambda_i Z_{ii}$ and hence $|Z_{il}|\le2\psi(1)\rho_0^{|i-l|/2}$.

The determinantal law with kernel $K_*=K(K+\lambda_j(K)I_n)^{-1}$ conditioned on size $j$ is the tilted law by expansion of $\det(I_n+K/\lambda_j(K))$. The size $N$ is a sum of independent Bernoulli variables with parameters $p_i=\lambda_i/(\lambda_i+\lambda_j)$. Selecting precisely the first $j$ modes gives
\[
 \PP(N=j)\ge\tfrac12\prod_{r\ge1}(1+\rho_0^r)^{-2}>0,\qquad
 \sum_i p_i(1-p_i)=O(1).
\]
Writing $F=f(Z)$, the one- and two-point determinants give the unconditioned variance
\[
\tr(F^2K_*(I_n-K_*))+\|[F,K_*]\|_{\rm HS}^2/2. \]
The commutator norm is at most $\operatorname{Lip}(f)\|[Z,K_*]\|_{\rm HS}$ entrywise in the node basis. In the eigenbasis the latter squared is bounded by a constant times $\sum_{r\ge1}r\rho_0^r$ since $\sum_i(p_i-p_{i+r})^2\le r$ over valid indices. The conditional variance is bounded by the unconditioned variance divided by $\PP(N=j)$, using the unconditioned mean as a trial center. This bounds the second derivative of the log moment generating function on the entire real axis. Integration and Chernoff's bound give
\begin{equation}\label{tails}
 \PP_{\BB,j}(|X_P-\E_{\BB,j}X_P|>u)\le 2e^{-c_*u^2}.
\end{equation}

\subsection{Changing the measure and coupling the sizes}
For each fixed $\epsilon>0$ we have $\PP_{\LL,j}(|X_P|>\epsilon n)=o(1)$. We spell out the restriction in the variational argument of \cite[Sections 2--3]{L}. The Fourier expansion there represents the minor sum by a positive sum over $P$ and $j$ distinct frequencies $2\pi m/T$. The upper bound for the limsup of the log sum divided by $n^2$ is minus the infimum of the spherical logarithmic energy of the difference of the two measures, each of mass $q$, on the real grid interval and imaginary axis, with caps $\gamma_0$ and $\tau\,dy/(2\pi)$. Restricting the first empirical measure by $|\sigma_P(1/\mathfrak r_A)-\tau/2|\ge\epsilon$ preserves this upper bound with the same closed restriction. Indeed the mixed kernel is continuous on the separated compactified sets, truncating each self-kernel at height $H$ costs at most $2jH/n^2$ in normalized energy, and a limiting atom at infinity has infinite energy. The summable frequency factors and the number of real subsets cost $o(n^2)$ in the logarithm. The unrestricted lower bound and elimination of the imaginary measure in \cite{L} give the unique first optimizer $\mu$, excluded by the restriction. Compactness gives a strict gap.

Now $d\PP_{\LL,j}/d\PP_{\BB,j}=d_A/D_j$. Choose $\epsilon_0$ so $C\epsilon_0<c_*/16$ in \eqref{tilt} and choose a reference value $b_*$ on this region. By Lemma~\ref{center} and \eqref{tails}, $|X_P|\le\sqrt n$ with probability tending to one under $\BB$. Thus $D_j\ge\tfrac12\exp(b_*-n\epsilon_n-O(n^{-1/2}))$. For fixed $\alpha>0$, sum \eqref{tilt} over unit strips of $|X_P|$ between $\alpha\sqrt n$ and $\epsilon_0n$. After division by $D_j$ their probability under $\LL$ is at most
\[
 C e^{2n\epsilon_n+O(1)}\sum_{r\ge\lfloor\alpha\sqrt n\rfloor}e^{-c_*r^2/8}=o(1).
\]
Together with the macroscopic bound this proves $X_P/\sqrt n\to0$ in probability under both laws.

\begin{proof}[Proof of Proposition~\ref{propB}]
The generating polynomial proportional to $\det(\BB^{-1}+\operatorname{diag}(y_i))$ is stable since the imaginary part of the matrix is positive definite when all $\im y_i>0$. The covering property \cite[Proposition 2.3]{PP} gives a coupling $P\subset Q$ with laws $\PP_{\BB,j-1}$ and $\PP_{\BB,j}$. Both sizes have positive probability. On $E_\alpha=\{|X_P|\le\alpha\sqrt n\}$ the absolute log ratio of $d_A(Q)$ and $d_A(P)$ is at most $C\alpha^2+o(1)$ by \eqref{edge}. Their expectations with the indicator of $E_\alpha$ are respectively $D_j(1-o(1))$ and $D_{j-1}(1-o(1))$. For the first use $|X_Q-X_P|\le1/a$ and the tail just proved under $\LL$. Hence $\limsup|\log D_j-\log D_{j-1}|\le C\alpha^2$. Let $\alpha\downarrow0$.
\end{proof}

\section{A check close to the transition}
The logarithmic error at the midpoint splits into three terms. For $\varphi(t)=1+t$, $q=1/2$, $\tau=0.70$ and $k=(n+1)/2$, put $\mathfrak s_n=\log(2\pi)-nS$. We use the equilibrium equations in the accompanying script, giving $A\simeq0.29993524$ and $S\simeq2.51150224$. The equilibrium calculation uses double precision. For reproducibility the scripts solve for the interval endpoints and the radius by imposing the hole mass, the radius equation and the arcsine compatibility condition for the finite Hilbert transform in the appendix. The two spectra use $4n+55$ decimal digits. The entries are rounded diagnostics, without certified error bounds.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$&$\log a_k(\BB)-\mathfrak s_n$&$\log(D_k/D_{k-1})$&$\log(\lambda_k(\LL)/a_k(\LL))$\\
\midrule
21&$-0.02235$&$-0.05997$&$0.000742$\\
39&$-0.01204$&$-0.05286$&$0.000429$\\
57&$-0.00824$&$-0.04885$&$0.000309$\\
81&$-0.00580$&$-0.04512$&$0.000228$\\
105&$-0.00447$&$-0.04223$&$0.000183$\\
\bottomrule
\end{tabular}
\end{center}
The comparison of minor sums dominates the error here. The proof gives no uniform rate for that term as $A$ tends to zero. Determining its asymptotics when the observation time approaches the critical time remains open in this analysis.

\appendix
\section{Regularity for the uniform grid on [1,2]}
We verify (RI) directly at the chosen mass. Squaring the transformed variable makes the weighted upper constraint affine.

Put $r=z^2$, $\alpha=z_A(1)^2$, $\beta=z_A(2)^2$. Here $r$ is a local coordinate. We have $\beta/\alpha\le4$. Write $d\nu(z)=f_0(z^2)\dd z$ and set
\[
 0\le f_0(r)\le(1+A^2/r)/2,\qquad h(r)=rf_0(r),\quad g(r)=(r+A^2)/2.
\]
Let $\mathcal H h(r)=\operatorname{PV}\int_\alpha^\beta h(t)/(r-t)\dd t$ and $U_0(r)=G\nu(\sqrt r)-\tau A^2/(2\sqrt r)$. Distributionally and almost everywhere,
\[
 2r^{3/2}U_0'(r)=\tau A^2/2-r\mathcal H f_0(r)
 =\tau A^2/2-\int_\alpha^\beta f_0(t)\dd t-\mathcal H h(r).
\]
The radius equation gives $\int f_0(t)\dd t/t=\tau$, so $\int f_0\ge\alpha\tau>\tau A^2/2$. At the equilibrium level $c$ the continuous potential is at most $c$ on the occupied support and at least $c$ on the hole support.

Where $U_0>c$ the density $h$ vanishes. The right side of the derivative identity is strictly increasing there, excluding an interior maximum. On a component adjoining the left endpoint it is positive by the first expression, and on one adjoining the right endpoint it is negative by the second. Thus $U_0\le c$.

Both endpoints lie strictly below $c$. To see this, the inward difference quotient has positive lower limit at each end. Write the kernel as $2\log(\sqrt r+\sqrt t)-\log|r-t|$ with density $f_0(t)/(2\sqrt t)$. For inward step $s$ and endpoint distance $v$ the singular increment is $\log(v/|v-s|)$. On $v>2s$ its quotient by $s$ tends to $1/v$ and is bounded by $2/v$. If the integral against $1/v$ diverges, Fatou gives infinite lower limit and the remaining part is bounded by scaling. Otherwise on $v\le2s$ the scaled density has vanishing $L^1$ norm since $1/s\le2/v$. Its uniform bound and integrability of the scaled logarithm make that contribution vanish. Adding the smooth part gives the inward signs of the derivative identity above, strictly positive at the left and strictly negative in the increasing coordinate at the right.

Any interior component of $U_0<c$ is saturated, so $h=g$ there. There $(\mathcal H(g-h))'\le0$ and
\[
 2(\mathcal H g)'=\log\frac{r-\alpha}{\beta-r}
 +(r+A^2)\left(\frac1{r-\alpha}+\frac1{\beta-r}\right)>0 .
\]
Indeed with $y=(r-\alpha)/(\beta-\alpha)$ the second term equals $1/(1-y)+(\alpha+A^2)/((\beta-\alpha)y(1-y))$. The full expression is at least $\log y+1+1/(3y)\ge2-\log3$. Thus the scaled derivative strictly decreases there, excluding an interior minimum. The level set is one interior interval $J$ of positive length since the hole mass is positive.

On $J$ we have $\mathcal H(g-h)=\mathcal H g-\tau A^2/2+\int f_0$. The right side is analytic with strictly positive derivative. The bounded solution supported on $J$ is a square root of the product of endpoint distances times a positive analytic factor by finite Hilbert inversion \cite[(2.1), Lemma 2.3]{C}, since the divided difference of the right side is positive. In the interior $h$ is analytic. At a zero it would vanish at least quadratically, giving $(\mathcal H h)'(r)=-\int h(t)/(r-t)^2\dd t<0$, contrary to constancy. At both ends $h=g>0$. Returning to $z$ and then to $t$ gives one band between two saturated regions and proves (RI).

\paragraph{Disclosure.} OpenAI ChatGPT and Anthropic Claude assisted with mathematical exploration, proof development, numerical checks and review. ChatGPT also assisted with code and manuscript preparation. The proofs have not been formally verified.


\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{BKMM} J. Baik, T. Kriecherbauer, K. T.-R. McLaughlin and P. D. Miller, Uniform asymptotics for polynomials orthogonal with respect to a general class of discrete weights and universality results for associated ensembles: announcement of results, \href{https://arxiv.org/abs/math/0212149}{arXiv:math/0212149}.
\bibitem{BBP1} M. Bertero, P. Boccacci and E. R. Pike, On the recovery and resolution of exponential relaxation rates from experimental data: a singular-value analysis of the Laplace transform inversion in the presence of noise, \href{https://doi.org/10.1098/rspa.1982.0117}{\emph{Proc. R. Soc. Lond. A} \textbf{383} (1982), 15--29}.
\bibitem{BBP2} M. Bertero, P. Boccacci and E. R. Pike, On the recovery and resolution of exponential relaxation rates from experimental data. II. The optimum choice of experimental sampling points for Laplace transform inversion, \href{https://doi.org/10.1098/rspa.1984.0045}{\emph{Proc. R. Soc. Lond. A} \textbf{393} (1984), 51--65}.
\bibitem{BBP3} M. Bertero, P. Brianzi and E. R. Pike, On the recovery and resolution of exponential relaxation rates from experimental data. III. The effect of sampling and truncation of data on the Laplace transform inversion, \href{https://doi.org/10.1098/rspa.1985.0024}{\emph{Proc. R. Soc. Lond. A} \textbf{398} (1985), 23--44}.
\bibitem{BG85} M. Bertero and F. A. Gr\"unbaum, Commuting differential operators for the finite Laplace transform, \href{https://doi.org/10.1088/0266-5611/1/3/004}{\emph{Inverse Problems} \textbf{1} (1985), 181--192}.
\bibitem{BG} G. Borot and A. Guionnet, Asymptotic expansion of $\beta$ matrix models in the multi-cut regime, \emph{Forum Math. Sigma} \textbf{12} (2024), \href{https://arxiv.org/abs/1303.1045}{arXiv:1303.1045}.
\bibitem{BGK} G. Borot, A. Guionnet and K. K. Kozlowski, Large-$N$ asymptotic expansion for mean field models with Coulomb gas interaction, \href{https://arxiv.org/abs/1312.6664v2}{arXiv:1312.6664v2}.
\bibitem{PP} R. Pemantle and Y. Peres, Concentration of Lipschitz functionals of determinantal and other strong Rayleigh measures, \href{https://arxiv.org/abs/1108.0687}{arXiv:1108.0687}.
\bibitem{C} S. Zhanakhmetov, The central eigenvalues of weighted Cauchy matrices with one free interval, \href{https://hexagonmath.org/2612.09815v1}{Hexagon 2612.09815v1}.
\bibitem{L} S. Zhanakhmetov, A spectral transition for finite-time Laplace Gram matrices, \href{https://hexagonmath.org/2612.11554v1}{Hexagon 2612.11554v1}.
\end{thebibliography}
\end{document}